\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=153mm,height=233mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and sixth paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\adj}{\operatorname{adj}}

\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathbf 1}
\newcommand{\sig}{\sigma}
\newcommand{\logp}{\log_+}
\newcommand{\cl}{c_\theta}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Psum}[2]{P_{#1}(#2)}
\newcommand{\Dk}{D_{p,q,k}}
\newcommand{\Rk}{R_{p,q,k}}
\newcommand{\Nk}{N_{p,q,k}}
\newcommand{\DD}{D_{p,q}}
\newcommand{\TT}{\mathcal T}
\newcommand{\vshape}{a_q}
\newcommand{\J}{\mathcal J_q}
\newcommand{\uone}{u u^*}
\newcommand{\fm}{\frac{\dd z}{2\pi}}
\allowdisplaybreaks[1]
\title[CGI 106 --- Small powers of positive matrices]{CGI 106 --- Sharp Bounds for Small Powers of Positive Matrices and the Dimension Needed to Approach Them}
\hypersetup{pdftitle={CGI 106 — Sharp Bounds for Small Powers of Positive Matrices and the Dimension Needed to Approach Them}}
\subjclass[2020]{Primary 47B10, 47A60. Secondary 15A18, 47A55, 47B35}
\keywords{Fractional powers, Schatten quasi-norm, operator monotonicity,
rank-one perturbation, spectral shift, extremizing sequence}
\begin{document}

\begin{abstract}
For \(0<p<q<1\), the ratio of the singular value \(q\)-power sum of
\(A^{p/q}-B^{p/q}\) to the \(p\)-power sum of \(A-B\) exceeds one
for some positive matrices of order two. This order is minimal.
For fixed \(q\) as \(p\) tends to zero, the supremum over all orders
is \(p^{q-1}q^{-q}\mathcal J_q(1+O_q(p))\), where a strictly concave
scalar integral determines \(\mathcal J_q\). Approaching the leading
term to relative error \(\varepsilon\) requires asymptotically
\(\log^2(1/\varepsilon)/(4\pi^2qp)\) dimensions when \(p=o(\varepsilon)\)
and \(\varepsilon\) tends to zero. The same threshold holds for
the number of singular values retained in both sums. We characterize
extremizing rank-one perturbations and determine the required depth
of a dyadic root tower for their spectra.
\end{abstract}
\maketitle

\section{The problem and the results}

For nonnegative scalars, $|x^\theta-y^\theta|\le |x-y|^\theta$
whenever $0<\theta<1$. To see where the corresponding power-sum
bound fails for matrices, take the Gaussian integer pair
\[
 A=\begin{pmatrix}2&i\\-i&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 R(q)=\frac{\tr|\sqrt A-\sqrt B|^q}{\tr|A-B|^{q/2}}.
\]
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}rrrl@{}}\toprule
Output $q$ & Input $p$ & $R(q)$ & Comparison with one\\ \midrule
$1$ & $0.5$ & $0.874032$ & below\\
$0.72$ & $0.36$ & $0.998433$ & below\\
$0.71$ & $0.355$ & $1.004134$ & above\\
$0.50$ & $0.25$ & $1.154789$ & above\\
\bottomrule\end{tabular}
\end{center}
The ratio crosses one between $q=0.71$ and $q=0.72$.
At $q=0.50$ the excess is about $15.48\%$. For this pair the
unique crossing lies in $(0.71723,0.71724)$. Over all positive
matrices the threshold is $q=1$. Proposition~\ref{p:two} gives
an order-two example for every $0<p<q<1$. How large can the ratio
be, and what dimension is needed to approach its supremum?

Throughout, positive means positive semidefinite. Start with
complex matrices of arbitrary finite order, and write
\[
 \Psum{r,k}{X}=\sum_{j=1}^k s_j(X)^r,\qquad
 \Psum{r,\infty}{X}=\tr |X|^r=\|X\|_r^r ,
\]
where the singular values are decreasing and padded with zeros.
Use the ordinary trace. Fix
\[
 0<p<q<1,\qquad \theta=p/q,\qquad \cl=\sin(\pi\theta)/\pi.
\]
For \(1\le k\le\infty\) put
\begin{equation}\label{e:D}
 \Dk=\sup_{A,B\ge0,\ A\ne B}
       \frac{\Psum{q,k}{A^\theta-B^\theta}}{\Psum{p,k}{A-B}},
 \qquad \DD=D_{p,q,\infty}.
\end{equation}
Let \(\Rk\) denote the same supremum with \(A-B\) positive
of rank one, and let \(\Nk\) denote the full-sum supremum
in dimension at most \(k\). The three constants satisfy
\(\Nk\le\Rk\le\Dk\), with equality at infinity
(Lemma~\ref{l:reduce}).

\subsection{The sharp constant}
For \(0<v<1\) and \(z\in\R\) define
\begin{equation}\label{e:S}
 \sig_v(z)=\frac{2\pi\sin\pi v}{\cosh(2\pi z)+\cos\pi v},
 \qquad J_q(v)=\int_{\R}\sig_v(z)^q\fm,\qquad
 \J=\max_{0<v<1}J_q(v).
\end{equation}
This integral is strictly concave in \(v\). Its maximizer
\(\vshape\) increases strictly from \(1/2\) to 1 as \(q\)
runs from 0 to 1. The table gives values rounded from
\eqref{e:S}.

\begin{table}[ht]
\caption{The optimal logarithmic density and the power-sum constant.}
\label{tab:one}
\centering
\begin{tabular}{rrrr}
\toprule
\(q\)&\(\vshape\)&\(\J\)&\(q^{-q}\J\)\\
\midrule
\(1/8\)&0.559976&0.553939&0.718370\\
\(1/4\)&0.616486&0.378393&0.535129\\
\(1/3\)&0.653162&0.350692&0.505785\\
\(1/2\)&0.726166&0.362911&0.513234\\
\(2/3\)&0.801924&0.436942&0.572556\\
\(3/4\)&0.842486&0.501486&0.622247\\
\(7/8\)&0.910295&0.655572&0.736824\\
\bottomrule
\end{tabular}
\end{table}

\begin{thm}\label{t:full}
For \(0<p<q<1\) one has
\begin{equation}\label{e:full}
 \DD\ \ge\ \cl^q \J \vshape^{-p}\frac{\pi}{\sin\pi p}.
\end{equation}
For fixed \(0<q<1\), as \(p\downarrow0\),
\begin{equation}\label{e:asymp}
 \DD=\cl^q\big(\J/p+O_q(1)\big)
     =p^{q-1}q^{-q}\J\,(1+O_q(p)).
\end{equation}
Real symmetric pairs with a positive rank-one difference
give the full supremum.
\end{thm}

The best constant in
\(\|A^\theta-B^\theta\|_q\le C\|A-B\|_p^\theta\)
is thus \(C=\DD^{1/q}\). For \(q=1/2\), the coefficient of \(1/\sqrt p\) in the
power-sum constant is approximately \(0.513234\).

\subsection{Dimension and partial sums}
Use \(V_{p,q,k}\) for any of
\[
 p\cl^{-q}\Nk,\qquad p\cl^{-q}\Rk,\qquad p\cl^{-q}\Dk.
\]
In particular \(V_{p,q,\infty}=\J+O_q(p)\).
Decreasing the number of available dimensions or positions
has a cost which is exponentially small in \(\sqrt{pk}\)
when \(pk\) is large.

\begin{thm}\label{t:dim}
Fix \(0<q<1\). For every \(0<\kappa<2\pi\sqrt q\) there
are positive constants such that for all sufficiently small
\(p\) and all finite \(k\), with \(b=pk\),
\begin{equation}\label{e:cost}
 c_q(1+\sqrt b)\,\ee^{-2\pi\sqrt{qb}}-C_qp
 \ \le\ \J-V_{p,q,k}
 \ \le\ C_{q,\kappa}\big(\ee^{-\kappa\sqrt b}+p\big).
\end{equation}
Consequently \(V_{p,q,k}\to\J\) as \(p\downarrow0\)
if and only if \(pk\to\infty\). For each of the three choices,
as \(\eps\downarrow0\) with \(p=o(\eps)\),
\begin{equation}\label{e:dim}
 \min\{k: V_{p,q,k}\ge(1-\eps)\J\}
 \ \sim\ \frac{\log^2(1/\eps)}{4\pi^2 q p}.
\end{equation}
The same formula holds with \(V_{p,q,\infty}\) in place
of \(\J\) in the set on the left.
\end{thm}

We give an explicit tail integral in the lower bound for
the cost. The construction for the other bound uses a
single perturbation and an interlacing with variable spacing.
The minimum in \eqref{e:dim} requires no monotonicity of
the quotients in \eqref{e:D} as functions of \(k\).

\begin{thm}\label{t:short}
Write \(E_{p,q,k}\) for any of \(\Nk,\Rk,\Dk\).
For fixed \(0<q<1\), if \(p\downarrow0\) and \(pk\to0\),
then
\begin{equation}\label{e:short}
 E_{p,q,k}\sim k^{1-q}.
\end{equation}
In the joint limit \(p\downarrow0,\ q\uparrow1\),
\begin{equation}\label{e:joint}
 E_{p,q,k}=(1+o(1))\min(k,1/p)^{1-q}
\end{equation}
uniformly in \(1\le k\le\infty\).
\end{thm}

\subsection{Extremizing spectra}
Take \(A=B+\uone,\ B\ge0,\ \|u\|=1\). Write
\(\alpha_i,\beta_i\) for the eigenvalues of \(A,B\),
respectively, in decreasing order. The intervals
\((\beta_i,\alpha_i)\) have disjoint interiors.
Let
\[
 \xi(t)=\sum_i\id_{(\beta_i,\alpha_i)}(t),\qquad
 \eta(x)=\xi(\ee^{-x}),\qquad
 h_0(x)=\frac1{2(\cosh x+1)}.
\]
The change to the logarithmic coordinate uses the normalization
\(\tr(A-B)=1\). We use convolution on the real line.

\begin{thm}\label{t:rigid}
Fix \(0<q<1\). For any sequence of the above pairs, with
\(p\downarrow0\) and variable order, the following are equivalent.
\begin{enumerate}
\item \(\tr\big[(A^\theta-B^\theta)^q\big]/\DD\to1\).
\item \(p\int_0^\infty \ee^{-p x}|h_0*\eta(x)-\vshape|^2\dd x\to0\).
\item For every \(f\in L^1(\R)\),
\(p\int_0^\infty\ee^{-p x}|f*(\eta-\vshape)(x)|^2\dd x\to0\).
\end{enumerate}
In these cases, writing \(Z=(A^\theta-B^\theta)/\cl\),
\begin{equation}\label{e:law}
 p\tr F(Z)\ \longrightarrow\
 \int_0^\infty\!\int_{\R}
     F\big(\ee^{-t/q}\sig_{\vshape}(z)\big)\fm\dd t
\end{equation}
for every Lipschitz function \(F\) on \([0,\infty)\) with \(F(0)=0\),
and also for \(F(y)=y^q\).
\end{thm}

For instance, put \(\alpha_j=\ee^{-jh}\) and
\(\beta_j=\ee^{-(j+v)h}\) for \(0\le j<n\), with \(0<v<1\).
Rescale the pair by its trace difference. If \(h\to0\)
and \(pnh\to\infty\), this sequence is extremizing precisely
when \(v=\vshape\). The condition concerns local averages.
The function \(\eta\) itself takes only the values zero and one.

\begin{ex}[Changing the shift at fixed order]\label{ex:large}
Take $n=2300$, $h=0.69$, $p=0.0048$ and $q=1/2$ in the preceding
construction. With the same normalization $\tr(A-B)=1$ for each
pair, the calculation in \texttt{anc/large.py} gives
\[
\begin{array}{c|cc}
 v&0.4&a_{1/2}\simeq0.72616617\\ \hline
 p\tr(Z^q)&0.307299516&0.364961742
\end{array}
\]
rounded to nine decimal places. The second value exceeds the first by
about $18.76\%$. This comparison uses the limiting optimal density.
The optimizer at this finite order may differ.
\end{ex}

\subsection{Background and proof}
The inequality of Birman, Koplienko and Solomyak \cite{bks}
and its extension by Ando \cite{ando} give weak majorization
of the singular values of the difference of the powers by
those of \(|A-B|^\theta\). It follows that the constant in
\eqref{e:D} is one for \(q\ge1\) and \(0<p<q\).
Ricard \cite[Theorem~3.2]{ric} proved H\"older estimates
including the quasi-Banach range. Huang, Sukochev and Zanin
\cite{hsz} obtained estimates for a wider function class in
symmetric spaces. Our question is the sharp behavior of the
constants in the positive cone. CGI~105 \cite{signed}
treats the signed power on spectra of both signs. Its leading
term comes from pairs of opposite signs and has order \(1/p\)
in the power sum. In the positive cone that contribution vanishes.
The rank problem in CGI~73 \cite{sqrt} concerns a fixed exponent
\(1/2\) and individual singular values. Here the exponent
varies, and the dimension is measured by proximity to
the optimal power sum.

We reduce the full problem to a positive rank-one perturbation.
Its resolvent gives a Gram kernel in the logarithmic variable.
At constant slope \(v\) the kernel, after removal of a weight,
is convolution with Fourier multiplier \(\sig_v\).
For an arbitrary interlacing we use a continuous resolution
of the identity and the scalar tangent inequality for \(x^q\),
as in the coherent state method of Berezin and Lieb
\cite{ber,lieb}. A positive Fourier measure in the tangent
weight lets us control the varying slope. Retaining the
spectral projection in this argument gives the dimension
bound. For the converse we choose the density of the
interlacing separately on consecutive logarithmic intervals.

\section{Reduction and logarithmic coordinates}\label{s:kernel}

For \(0<q<1\) the sums \(\Psum{q,k}X\) are subadditive.
For the full sum this follows by integrating
\[
 \sum_j\min(s_j(X),t)=
 \min_{X=Y+Z}\{\|Y\|_1+t\rank Z\}
\]
against \(q(1-q)t^{q-2}\dd t\). The minimum identity follows
by rank interlacing and truncation of a singular value
decomposition. For a partial sum compress to the first \(k\)
left and right singular vectors of the sum before applying
the full inequality. We use the same facts for compact
operators by taking limits.

\begin{lem}\label{l:reduce}
In any fixed dimension the full-sum supremum in \eqref{e:D}
equals its restriction to real pairs with \(A-B\) a positive
rank-one projection. For finite \(k\),
\begin{equation}\label{e:transfer}
 1\le\Rk\le\Dk\le
 \frac{\Rk}{1-(1-\Rk/k)^k}
 \le \frac{\Rk}{1-\exp(-\Rk)}.
\end{equation}
One also has \(\Dk\le k^{1-q}\).
\end{lem}

\begin{proof}
Raise \(A\) by the negative part of \(A-B\) and \(B\)
by its positive part. They reach the same positive matrix.
Use one eigenvalue at each step and apply subadditivity to
the differences of their powers. By scaling, each step of
size \(d\) costs at most the rank-one supremum times \(d^p\).
The sum of these weights is \(\tr|A-B|^p\).
A rank-one step is real in a basis diagonalizing the initial
matrix, after adjusting the phases. This proves the first
assertion and \(\Nk\le\Rk\).

We recall the proof of the power case of Ando's inequality. For \(E,H\ge0\) and \(f_t(x)=x/(x+t)\),
the resolvent identity gives
\[
 f_t(E+H)-f_t(E)=D f_t(DHD)D,\qquad
 D=(I+E/t)^{-1/2}.
\]
Each eigenvalue is bounded above by the corresponding
one of \(f_t(H)\), by contraction and scalar monotonicity.
Integrating against \(\cl t^{\theta-1}\dd t\) and using
Ky Fan's inequality gives the partial trace estimate for
a positive increment. In the general case the difference
is a positive increment from \(B\) minus one from \(A\)
at their common upper endpoint. The positive eigenvalues
are bounded by those of the first increment and the absolute
negative ones by those of the second, by the min--max principle.
Combining the two partial trace bounds gives
\begin{equation}\label{e:ando}
 \Psum{1,k}{A^\theta-B^\theta}\le \Psum{\theta,k}{A-B}.
\end{equation}
By scalar concavity the \(q\)-th power sum is at most
\(k^{1-q}\Psum{1,k}{A^\theta-B^\theta}^q\).
Using \((\sum t_j)^q\le\sum t_j^q\) gives \(\Dk\le k^{1-q}\).

Normalize \(x_j=s_j(A-B)^p\) by scaling so that
\(\sum_{j\le k}x_j=1\), and put \(T_m=\sum_{j=m+1}^k x_j\).
Use the two increasing paths only for the first \(m<k\)
eigenvalues in absolute value. The two remaining endpoints
are at distance \(s_{m+1}(A-B)\) in operator norm.
By \eqref{e:ando} with \(k=1\), and by subadditivity,
the cost is at most
\[
 R(1-T_m)+kx_{m+1},\qquad R=\Rk .
\]
Here \(1\le R\le k\), the first inequality by scalar tests.
If every such bound were greater than \(R+d\), then
\(T_{m+1}<(1-R/k)T_m-d/k\). Put
\(u=1-R/k\) and \(d=Ru^k/(1-u^k)\).
Iteration from \(T_0=1\) gives \(T_k<0\), proving
\eqref{e:transfer}.
\end{proof}

\subsection{The first order at which the scalar bound fails}
Consider first the pair in the introduction. The difference $A-B=(1,-i)^{\mathsf T}(1,i)$ has one nonzero singular value,
equal to two. Since $A^2-3A+I=0$ and $B^2=B$, the positive matrix
$Y=A^{1/2}-B^{1/2}=(A+I)/\sqrt5-B$ has
\[
 \tr Y=\sqrt5-1,\qquad \det Y=1-\frac{2}{\sqrt5}.
\]
Writing $a\ge b$ for the eigenvalues of $Y/\sqrt2$, we obtain
\[
 R(q)=a^q+b^q,\qquad
 R(1/2)=\frac{\sqrt{\sqrt5-1+2\sqrt{1-2/\sqrt5}}}{2^{1/4}}.
\]
The ratios on the first page are rounded. Both $a$ and $b$ belong to $(0,1)$, so $R$ decreases
strictly from two to zero. Its unique crossing $q_*$ satisfies
\[
                      0.71723<q_*<0.71724.
\]
Indeed the characteristic polynomial gives $0.80876405<a<0.80876406$
and $0.06526798<b<0.06526799$. At the left endpoint the two terms
exceed $0.8587901$ and $0.1412106$, respectively. At the right endpoint they
are below $0.8587884$ and $0.1412069$. Each comparison follows by raising
positive rationals to integer powers, as checked in \texttt{anc/two106.py}.

For general exponents let $\mathcal R_{p,q}(A,B)$ denote the
full-sum quotient in \eqref{e:D}.
\begin{prop}\label{p:two}
For every $0<p<q<1$ the least dimension admitting
$\mathcal R_{p,q}(A,B)>1$ is two. Both inputs can be positive definite over $\mathbb Z[i]$
with positive rank-one difference. The same least dimension holds with
both sums truncated to any $k\ge2$ positions, padding with zeros.

\end{prop}
\begin{proof}
Set $\theta=p/q$, $\delta=2^{-\theta}-1/2>0$ and $w=\delta/2$. Take
\[
 u=\binom10,\qquad v=2^{-1/2}\binom{1}{-i},\qquad
 U=uu^*,\quad V=vv^*,\quad B=tV,\quad A=U+B .
\]
Choose
\[
 m=\left\lceil\frac{\log_2(1/w)}{\theta}
                   \max\!\left(1,\frac{q}{1-q}\right)\right\rceil,
 \qquad t=2^{-m}.
\]
Then $t^\theta\le w$ and $t^{\theta(1-q)}\le w^q$. The denominator
is one. Since $B\le A\le B+I$, operator monotonicity and the scalar
power inequality give $0\le Y=A^\theta-B^\theta\le I$. Testing on $u$
and using $A^\theta\ge U$ gives $\lambda_{\max}(Y)\ge 1-t^\theta/2$.

For a positive matrix $H$ of order two, its adjugate interchanges the
two eigenvalues in an eigenbasis, so $\adj(H^\theta)=(\adj H)^\theta$.
The adjugate is linear in order two. It follows that
\[
 \adj A=I-U+t(I-V)\le I-U+tI,\qquad
 \adj(A^\theta)\le I-U+t^\theta I .
\]
The determinant formula for a rank-one change and $\det A=t/2$ now give
\[
 \det Y=(t/2)^\theta-t^\theta v^*\adj(A^\theta)v
      \ge t^\theta(\delta-t^\theta)\ge w t^\theta .
\]
Thus $\lambda_{\min}(Y)\ge\det Y\ge w t^\theta$. Since $x^q\ge x$ on $[0,1]$,
\[
 \mathcal R_{p,q}(A,B)\ge 1-t^\theta/2+w^q t^p\ge 1+\tfrac12 w^q t^p .
\]

For strictly positive inputs let
\[
 r=\left\lceil\frac{3+q\log_2(1/w)}p\right\rceil,\qquad
 \varepsilon=t\,2^{-r}.
\]
Add $\varepsilon I$ to both matrices. Each power increases by a matrix
between zero and $\varepsilon^\theta I$. By the min--max principle the
eigenvalues of the positive difference change by at most $\varepsilon^\theta$,
so its $q$-power sum changes by at most $2\varepsilon^p\le w^q t^p/4$.
Multiplying the perturbed pair by $2^{m+r}$ gives Gaussian integer entries
and preserves the ratio by homogeneity. Scalar inputs satisfy $\mathcal R_{p,q}(A,B)\le1$,
which proves minimality.
\end{proof}
For $q\ge1$ and $0<p<q$, applying the increasing convex function
$x^q$ to the weak majorization in \eqref{e:ando} gives the bound
one for every partial sum. Equality holds for a nonzero scalar
paired with zero.

\subsection{The Gram kernel}
Let \(A=B+\uone\), allowing an arbitrary nonzero \(u\) for now.
For \(t>0\) set
\[
 \ell(t)=u^*(B+t)^{-1}u,\qquad
 L(x)=\log(1+\ell(\ee^{-x})).
\]
The determinant lemma and interlacing give
\begin{equation}\label{e:L}
 1+\ell(t)=\prod_j\frac{t+\alpha_j}{t+\beta_j},\qquad
 L(x)=\int_0^\infty\frac{\xi(t)}{t+\ee^{-x}}\dd t,\qquad
 \int_0^\infty \xi(t)\dd t=\|u\|^2.
\end{equation}
Thus \(L'=h_0*\eta\) and \(0\le L'(x)\le\min(1,\ee^x\|u\|^2)\).
Conversely every strictly interlacing list
\(\alpha_1>\beta_1>\alpha_2>\cdots>\alpha_n>\beta_n\ge0\)
gives such a pair. Expand the product in \eqref{e:L}
as \(1+\sum_j w_j/(t+\beta_j)\). All residues are positive
by interlacing. Take \(B=\diag(\beta_j)\) and \(u_j=\sqrt{w_j}\).

Define the even kernel
\[
 k_v(r)=\frac{\sinh(vr/2)}{\sinh(r/2)},\qquad k_v(0)=v,\qquad
 v(x,y)=\frac{L(x)-L(y)}{x-y},\qquad v(x,x)=L'(x).
\]
For real \(x\) and \(t=\ee^{-x}\) put
\begin{equation}\label{e:vector}
 V(x)=\sqrt t\,(B+t)^{-1}u\,\ee^{-L(x)/2}.
\end{equation}
The resolvent identity gives
\(\langle V(x),V(y)\rangle=k_{v(x,y)}(x-y)\).
The positive operator on \(L^2(\R)\) with kernel
\begin{equation}\label{e:K}
 K(x,y)=\ee^{-\theta(x+y)/2} k_{v(x,y)}(x-y)
\end{equation}
has the same nonzero eigenvalues as
\(Z=(A^\theta-B^\theta)/\cl\). Indeed the integral of the
resolvent difference gives
\[
 Z=\int_0^\infty
 \frac{t^\theta(B+t)^{-1}\uone(B+t)^{-1}}{1+\ell(t)}\dd t
   =\int_{\R}\ee^{-\theta x}V(x)V(x)^*\dd x .
\]
This is the product of the Gram factors in the opposite order.
The first identity uses
\(\int_0^\infty t^{\theta-1}/(1+t)\dd t=1/\cl\).

\subsection{Imaginary translations}
The integral \eqref{e:L} extends \(L\) analytically to
\(|\im x|<\pi\), and \eqref{e:vector} gives the analytic
vector there, with \(\sqrt t=\ee^{-x/2}\). For \(0<\tau<\pi\)
write
\[
 h_\tau(y)=\frac{\sin\tau}{2\tau(\cosh y+\cos\tau)} .
\]
Then \(h_\tau\) is a probability density, with limit \(h_0\).
Substitution in \eqref{e:L} gives
\begin{align}
 \im L(x+i\tau)&=\tau(h_\tau*\eta)(x)\in[0,\tau],\label{e:h}\\
 \|V(x\pm i\tau)\|^2&=\frac{\sin(\im L(x+i\tau))}{\sin\tau}.
                                                        \label{e:diag}
\end{align}
For the last equality,
\(\im\ell(\ee^{-x-i\tau})=\ee^{-x}\sin\tau
\|(B+\ee^{-x-i\tau})^{-1}u\|^2\).
In particular \(V\) is bounded in every closed substrip,
and \(\|V(x\pm i\tau)\|^2\le C_\tau\min(1,\ee^x)\)
for unit \(u\), since \(h_\tau\le C_\tau h_0\).
The constants \(C_\tau,C_q\) and similar bounds may change
at successive appearances.

We use \(\widehat f(z)=\int\ee^{-izx}f(x)\dd x\).
The elementary transforms are
\begin{equation}\label{e:transform}
 \widehat{k_v}=\sig_v,\qquad
 \widehat h_\tau(z)=\frac{\pi\sinh(\tau z)}{\tau\sinh(\pi z)},
 \qquad \widehat h_0(z)=\frac{\pi z}{\sinh(\pi z)} .
\end{equation}
To see the first formula, put \(w=\ee^x\) in the transform
of \(k_v\). With \(d_\pm=(1\pm v)/2-iz\) this gives the
integral of \((w^{d_--1}-w^{d_+-1})/(1-w)\) on the positive
axis. Splitting at one, inverting \(w\) on the second interval
and summing the geometric series yields
\(\pi\cot(\pi d_-)-\pi\cot(\pi d_+)\) by the partial
fraction expansion of the cotangent. This equals \(\sig_v(z)\).
Inversion with \(v=\tau/\pi\) gives the other formulas,
including the probability normalization at zero.

\section{The scalar maximum and its tangent}\label{s:scalar}

\begin{prop}\label{p:scalar}
For \(0<q<1\), \(J_q\) extends continuously by zero to both
endpoints and satisfies
\begin{equation}\label{e:ode}
 J_q''(v)=-\frac{\pi^2 q(1-q)}{\sin^2\pi v}J_q(v).
\end{equation}
Its unique maximum occurs at \(\vshape\in(1/2,1)\), strictly
increasing in \(q\). As \(q\downarrow0\),
\[
 \vshape=\tfrac12+\tfrac12 q+o(q),\qquad
 2\pi^2 q\J=1+q\log(4\pi)+O(q^2).
\]
As \(s=1-q\downarrow0\),
\[
 1-\vshape\sim s,\qquad \J=1+s\log s-s+o(s).
\]
\end{prop}

\begin{proof}
At zero the limit follows by dominated convergence. For
\(b=1-v\downarrow0\) use
\(\sig_v(z)\le C b/(b^2+z^2)\) on \(|z|\le1\) and
\(C b\exp(-2\pi|z|)\) outside. Splitting at \(|z|=b\)
gives the limit zero. Put \(x=\pi v,\ y=2\pi z\) and
\(P=\log(\sin x/(\cosh y+\cos x))\). Differentiation gives
\(\Delta P=-1/\sin^2 x\) and \(|\nabla P|^2=1/\sin^2 x\).
Integrate \(\Delta\exp(qP)\) in \(y\) to obtain
\eqref{e:ode}. All derivatives used here have integrable
bounds locally uniformly for \(0<x<\pi\).

Let \(\mathbb E_q\) use the probability density in \(y\)
proportional to \((\cosh y+\cos x)^{-q}\). Then
\begin{equation}\label{e:score}
 \frac{J_q'(v)}{q\pi J_q(v)}
 =\cot x+\sin x\,\mathbb E_q[(\cosh y+\cos x)^{-1}].
\end{equation}
This is positive at \(v=1/2\) and strictly increasing in
\(q\) at any fixed \(v\), since increasing \(q\) weights
larger values of the integrand more heavily. Together with
strict concavity this proves the claims about the maximum.

For \(v\) in a compact subinterval of \((0,1)\), write
\(\cosh y+\cos x=\ee^y(1+2\ee^{-y}\cos x+\ee^{-2y})/2\)
on \(y\ge0\). The factor in parentheses raised to \(-q\)
is \(1+O(q\ee^{-y})\) for small \(q\).
The expectation in \eqref{e:score} tends to zero, so
\(\vshape\to1/2\). At \(v=\vshape\) its numerator tends
to \(\int_{\R}(\cosh y)^{-1}\dd y=\pi\) and its denominator
is asymptotic to \(2/q\). This gives the first expansion
for \(\vshape\). The same factorization gives
\(2\pi^2 qJ_q(v)=(4\pi\sin x)^q(1+O(q^2))\), as required.

For \(q\uparrow1\), \eqref{e:transform} gives \(J_1(v)=v\).
Both \(J_q\) and \(J_q'\) converge at each interior point to
\(J_1\) and \(J_1'\). Hence \(\vshape\to1\), and the tangent
at \(1/2\) gives \(\limsup\J\le1\). Fixed interior values
give the opposite bound. By \eqref{e:ode},
\[
 J_q'(1/2)=\pi^2 qs\int_{1/2}^{\vshape}
                  J_q(v)\csc^2(\pi v)\dd v .
\]
On \([v_0,\vshape]\) the factor \(J_q(v)\) lies between
\(J_q(v_0)\) and \(\J\) for fixed \(1/2<v_0<1\) and large
enough \(q\). Letting \(v_0\) increase to one gives
\(b=1-\vshape\sim s\).

Finally, as \(b\downarrow0,\ q\uparrow1\),
\begin{equation}\label{e:bexp}
 J_q(1-b)=4^{q-1}\frac{\Gamma(q-1/2)}{\sqrt\pi\,\Gamma(q)}
             b^{1-q}+b^q(-1+o(1)).
\end{equation}
The first term is the integral of \((4b/(4z^2+b^2))^q\)
with our frequency measure. Divide the difference of the
integrands by \(b^q\). On \(|z|\le1\) the ratio before taking
powers is \(1+O(b^2+z^2)\), bounded away from zero. Thus
the difference after division stays bounded. Outside, use
\(C|z|^{-3/2}\) for \(q\ge3/4\). The limit of the integral
is the same as with \(q=1\), namely \(-1\).
The gamma coefficient at 1 has value one and derivative
zero by the duplication formula. Substitution of \(b\sim s\)
proves the last expansion.
\end{proof}

For the remainder of the proof fix \(q\) and abbreviate
\[
 s=1-q,\quad a=\vshape,\quad \sig=\sig_a,\quad
 \tau=\pi s,\quad C_a=(4\pi\sin\pi a)^{-s}.
\]

\begin{lem}\label{l:dual}
There is a finite positive even measure \(\rho\) with finite
second moment for which
\begin{equation}\label{e:dual}
 \sig(z)^{-s}=C_a\left(2\cosh(2\tau z)
             -\int_{\R}\cos(rz)\dd\rho(r)\right).
\end{equation}
For \(0<v<1\) let
\[
 \Lambda(v)=\int_{\R}\sig(z)^{-s}\sig_v(z)\fm
   =C_a\left(2\,\frac{\sin(\tau v)}{\sin\tau}
                     -\int_{\R} k_v(r)\dd\rho(r)\right).
\]
Then \(\Lambda(a)=\J\) and \(\Lambda'(a)=0\).
\end{lem}

\begin{proof}
We show that
\[
 R(y)=2\cosh(sy)-(2\cosh y+2\cos\pi a)^s
\]
is a Fourier transform of a finite positive measure.
First put \(R_0(y)=2\cosh(sy)-(2\cosh y)^s\).
This function and its first two derivatives decay exponentially
at both ends. Direct differentiation gives
\[
 (s^2-\partial_y^2)R_0=4s(1-s)(2\cosh y)^{s-2}.
\]
For \(d>0\), substitution of \(\ee^{2y}\) in the Fourier
integral gives
\[
 \int_{\R}(2\cosh y)^{-d}\ee^{-iuy}\dd y
   =\frac{|\Gamma((d+iu)/2)|^2}{2\Gamma(d)}.
\]
Thus \(\widehat R_0\ge0\), and it is integrable by the
differential equation. Since \(a>1/2\), the binomial series
expresses \(R-R_0\) as a positive combination of
\((2\cosh y)^{s-j}\), \(j\ge1\), with sum finite at zero.
Fourier inversion gives the asserted measure for \(R(2\pi z)\).
Its second moment is finite by Fatou's lemma applied to
\((R(0)-R(2\pi z))/z^2\) at zero. This proves \eqref{e:dual}.

In \eqref{e:transform} inversion extends to
\(|\im r|<2\pi\) by exponential decay, so
\(\int\cosh(2\tau z)\sig_v(z)\fm=k_v(2i\tau)\).
This gives the displayed formula for \(\Lambda\).
Differentiation under the first integral near \(a\) gives
\(\Lambda'(a)=J_q'(a)/q=0\).
\end{proof}

The concavity of \(\sin(\tau v)\) and convexity of \(k_v(r)\)
as functions of \(v\in[0,1]\) have opposite uses in
\eqref{e:dual}. The subtraction turns both into upper estimates.

\section{The upper estimate with two deficits}\label{s:upper}

For \(t\ge0\) and \(z\in\R\) put
\[
  S(z)=\sig(z)^q,\qquad Y(t,z)=\ee^{-t}S(z).
\]
Use the measure \(\dd t\,\dd z/(2\pi)\) on this half-plane.
For \(0<b<\infty\) let \(\lambda_b\) be the unique level for
which the set \(Y>\lambda_b\) has measure \(b\).
The tail is
\begin{equation}\label{e:tail}
 \TT_q(b)=\iint_{Y\le\lambda_b}Y(t,z)\fm\dd t
 =\int_\R\min(S(z),\lambda_b)\fm,\qquad \TT_q(\infty)=0.
\end{equation}
The level is determined by
\(b=\int\logp(S(z)/\lambda_b)\fm\).
The integral decreases continuously from infinity to zero
as the level increases from zero to \(S(0)\). Here
\(\logp y=\max(0,\log y)\) for \(y>0\).

\begin{prop}\label{p:strong}
For \(\|u\|=1\) and the kernel \eqref{e:K}, uniformly in the
order and in \(1\le k\le\infty\), for all sufficiently small \(p\),
\begin{align}
 p\Psum{q,k}K
 &\le \J+C_qp-s\TT_q(pk)\notag\\
 &\hspace{8mm}
 -c_q p\int_\R W(x)\,|(h_\tau*\eta)(x)-a|^2\dd x,\qquad
 W(x)=\frac{\ee^{-px}}{1+\ee^{-x/2}} .
 \label{e:deficit}
\end{align}
Here \(c_q>0\). The terms subtracted measure the cost of truncation and
the deviation from the optimal local average.
\end{prop}

\begin{proof}
Use two families of windows, with
\[
 w_\pm(x)=(1+\ee^{\mp x/2})^{-1},\qquad
 \chi_\pm=w_\pm^{1/2},\qquad
 g_H(x)=(\pi H^2)^{-1/4}\ee^{-x^2/(2H^2)}.
\]
On each family use its own width \(H\) and real parameter \(\gamma\),
as follows.
\[
 \begin{array}{c|cc}
 &H&\gamma\\\hline
 +&\theta^{-1/2}&-\theta\\
 -&1&1/4
 \end{array}
\]
Write \(\psi_{b,z}(x)=\chi(x)g_H(x-b)\ee^{izx}\), suppressing
the sign when possible. Plancherel's formula followed by
integration in \(b\) gives
\[
 \sum_\pm\iint|\langle f,\psi_{b,z}\rangle|^2\fm\dd b
 =\|f\|_2^2,\qquad f\in L^2(\R),
\]
since \(w_++w_-=1\).

Let \(P\) project onto \(k\) leading eigendirections of \(K\),
taking just its range if the rank is smaller or \(k=\infty\).
Write
\[
 m_b=\|\psi_{b,z}\|^2,\qquad
 \alpha_{b,z}=\|P\psi_{b,z}\|^2,\qquad
 F_b(z)=\langle K\psi_{b,z},\psi_{b,z}\rangle .
\]
The scalar inequality \(x^q\le s d^q+q d^{-s}x\)
for \(x\ge0,\ d>0\), applied in the eigenbasis to \(P\psi_{b,z}\)
with \(d=\ee^{\gamma b}\sig(z)\), yields
\begin{equation}\label{e:frame}
 \Psum{q,k}K\le
 \sum_\pm\iint\left(s\ee^{q\gamma b}S(z)\alpha_{b,z}
       +q\ee^{-s\gamma b}\sig(z)^{-s}F_b(z)\right)\fm\dd b .
\end{equation}
We used \(PKP\le K\). We first replace \(\alpha_{b,z}\)
by \(m_b\). We will restore the saving at the end.

\subsection*{The three window integrals}
The mass term is
\begin{equation}\label{e:mass}
 \int \ee^{q\gamma b}m_b\dd b
 =\ee^{q^2\gamma^2 H^2/4}\int \ee^{q\gamma x}w(x)\dd x .
\end{equation}
For the second term in \eqref{e:frame}, put
\[
 \omega=\theta+s\gamma,\qquad E=\exp(s^2\gamma^2 H^2/4).
\]
The two integrals from \eqref{e:dual} are
\begin{align}
 I&=\iint\ee^{-s\gamma b}2\cosh(2\tau z) F_b(z)\fm\dd b
 \notag\\
 &=2E\ee^{\tau^2/H^2}
 \int\ee^{-\omega x}|\chi(x+i\tau)|^2
       \frac{\sin(\tau(h_\tau*\eta)(x))}{\sin\tau}\dd x ,
                                                    \label{e:I}\\
 U(r)&=\iint\ee^{-s\gamma b}\cos(rz)F_b(z)\fm\dd b
 \notag\\
 &=E\ee^{-r^2/(4H^2)}
 \int \ee^{-\omega x}\chi(x+r/2)\chi(x-r/2) k_{v_r(x)}(r)\dd x ,
                                                    \label{e:U}
\end{align}
where \(v_r(x)=v(x+r/2,x-r/2)\).
Indeed \(F_b\) is the squared norm of the Fourier transform
of the vector function \(\chi g_H(\cdot-b)\ee^{-\theta x/2}V(x)\),
using real coordinates for \(u,B\) in \eqref{e:vector}.
For \eqref{e:I}, shift the transform to the two lines at
heights \(\pm\tau\) and use Plancherel and \eqref{e:diag}.
The functions \(\chi\) are analytic in \(|\im x|<2\pi\)
with the positive branch on the real line. The Gaussian and
the bounds following \eqref{e:diag} justify the contour shifts,
first on finite rectangles. The squared modulus of the shifted
Gaussian gains the factor \(\exp(\tau^2/H^2)\).
For \eqref{e:U} apply the real translation identity for Fourier
transforms and use the Gram formula. Integration of the Gaussian
in \(b\) proves all three identities. The right sides in
\eqref{e:I} are finite by the bounds below, also justifying
the integrations against \(\rho\).

For the minus family the mass in \eqref{e:mass} is bounded.
In \eqref{e:I} we have \(0<s/4\le \omega<1/2\) for small \(\theta\).
Use \(\|V(x+i\tau)\|^2\le C_q\min(1,\ee^x)\)
and boundedness of the shifted \(\chi_-\).
Thus \(I\le C_q\). Since \(U(r)\ge0\), the entire contribution
of the minus family is \(O_q(1)\).

\subsection*{The positive half-line}
For the plus family, \(\omega=p\) and
\[
 T=\int W(x)\dd x=\frac{2\pi}{\sin(2\pi p)}=\frac1p+O(p).
\]
The prefactors in \eqref{e:mass} and \eqref{e:I} apart
from 2 are \(1+O_q(p)\). Moreover
\(\big||\chi_+(x+i\tau)|^2-w_+(x)\big|\le C_q\ee^{-|x|/2}\).
Writing \(u_\tau=h_\tau*\eta\), we obtain
\begin{equation}\label{e:plus}
 \int \ee^{-pb}m_b\dd b=T+O_q(1),\qquad
 I=2\int W(x)\frac{\sin(\tau u_\tau(x))}{\sin\tau}\dd x+O_q(1).
\end{equation}
The analogous estimate on the real axis is
\begin{equation}\label{e:plusreal}
 U(r)=\int W(x) k_{v_r(x)}(r)\dd x+O_q(1+r^2).
\end{equation}
In fact the prefactor in \eqref{e:U} differs from one by
at most \(C_qp(1+r^2)\), and \(0\le k_{v_r(x)}(r)\le1\).
For \(x<0\), both \(w_+(x)\) and the product of the two
translated \(\chi_+\)'s are at most \(\ee^{x/2}\).
For \(x\ge0\) the product lies between \(w_+(x-|r|/2)\)
and \(w_+(x+|r|/2)\). The integral of their difference is
at most \(|r|\), since \(w_+\) is increasing with total
variation one. This proves \eqref{e:plusreal}.

Let \(M=\int W L'\). Then
\begin{equation}\label{e:weighted}
 \int W u_\tau=M+O_q(1),\qquad
 \int W v_r=M+O(|r|).
\end{equation}
Indeed \(\|W'\|_1\le2\), since \(W\) increases and then
decreases and is bounded by one. Convolution of \(\eta\)
with a probability density changes its weighted integral by
at most twice the first absolute moment of that density.
Use \(h_0,h_\tau\) and the fact that \(v_r\) is the centered
average of \(L'\) over length \(|r|\).

The tangent to \(\sin(\tau v)\) at \(a\) dominates this
function on \([0,1]\) by at least \(c_q(v-a)^2\).
This follows by strict concavity and the negative second
derivative at \(a\). The tangent to \(k_v(r)\) at \(a\)
lies below it, and \(|\partial_v k_v(r)|\le C(1+|r|)\).
Use these tangents in \eqref{e:plus} and
\eqref{e:plusreal}, respectively. With \eqref{e:weighted}
and the finite second moment of \(\rho\) this gives
\begin{align*}
 C_a\left(I-\int U(r)\dd\rho(r)\right)
 &\le T\Lambda(a)+(M-aT)\Lambda'(a)\\
 &\quad -c_q\int W|u_\tau-a|^2+O_q(1).
\end{align*}
Lemma~\ref{l:dual} cancels the linear term. Combining with
the mass terms in \eqref{e:frame}, multiplying by \(p\)
and using \(pT=1+O(p^2)\) gives \eqref{e:deficit}
without the tail.

\subsection*{The spectral projection}
Suppose \(k<\infty\). On the plus family
\(0\le\alpha_{b,z}\le m_b\) and
\(\iint\alpha_{b,z}\fm\dd b\le k\).
For every \(\lambda>0\) the saving from this family,
divided by \(s\) and multiplied by \(p\), is at least
\begin{equation}\label{e:save}
 p\iint\min(\ee^{-pb}S(z),\lambda)m_b\fm\dd b-pk\lambda .
\end{equation}
The function \(m_b\) is the distribution function of a
centered random variable, the sum of independent variables
with densities \(w_+'\) and \(g_H^2\). For nonnegative
decreasing \(f\) with integrable right tail, the function
\(y\mapsto\int_y^\infty f(b)\dd b\) is convex. Jensen's
inequality therefore gives \(\int f(b)m_b\dd b\ge\int_0^\infty f(b)\dd b\).
Apply this at each \(z\) in \eqref{e:save}, set \(t=pb\)
and take \(\lambda=\lambda_{pk}\). The result is
\(\TT_q(pk)\) by \eqref{e:tail}. This proves the proposition.
\end{proof}

For later use, with \(C=(4\pi\sin\pi a)^q\), we have
\begin{equation}\label{e:tailas}
 \TT_q(b)\sim \frac{C}{\pi\sqrt q}
              \sqrt b\,\ee^{-2\pi\sqrt{qb}}\qquad(b\to\infty).
\end{equation}
Indeed \(\log S(z)=\log C-2\pi q|z|+O_q(\ee^{-2\pi|z|})\).
Put \(U=\log(C/\lambda_b)\). The level equation yields
\(b=U^2/(4\pi^2 q)+O_q(1)\), by integrating the positive
part and using the integrable error. Thus
\(U=2\pi\sqrt{qb}+O_q(b^{-1/2})\).
Integrating the capped function in \eqref{e:tail} gives
\(\lambda_b(U/(2\pi^2q)+O_q(1))\), which proves
\eqref{e:tailas}.

\section{Lower bounds from a constant slope}\label{s:lower}

We first prove a trace bound for a weighted restriction of
convolution by \(k_a\). Denote the Fourier multiplier by
\(\sig(D)\). For bounded, nonnegative \(w\) of compact support,
\begin{equation}\label{e:ALT}
 \tr\big(w^{1/2}\sig(D)w^{1/2}\big)^q
       \ \ge\ \J\int_\R w(x)^q\dd x .
\end{equation}
This is the Araki--Lieb--Thirring inequality \cite{araki}
in the range \(0<q<1\). Here is a proof for the form needed.
Put \(E=\sig(D)^{1/2},\ G=w^{1/2}\) as operators on \(L^2(\R)\).
The three-lines theorem applied to \(E^z G^z\) on
\(0\le\re z\le1\) gives \(\|E^qG^q\|\le\|EG\|^q\).
One can first add positive multiples of the identity to
the factors and then pass to the limit. Applying the same
inequality to their exterior powers yields
\[
 \prod_{j\le l}s_j(E^qG^q)\le
       \prod_{j\le l}s_j(EG)^q,\qquad l\ge1 .
\]
Indeed exterior powers of positive operators commute with
taking positive powers, by spectral approximation. Both
products of the original factors \(EG,E^qG^q\) are
Hilbert--Schmidt by Plancherel. Weak majorization of the
logarithms gives \(\sum s_j(E^qG^q)^2\le\sum s_j(EG)^{2q}\).
For each finite prefix this follows by summing positive parts
above arbitrary levels and integrating against the second
derivative of \(x\mapsto\ee^{2x}\). Zeros follow by limits.
The squared Hilbert--Schmidt norm on the left is
\(\J\int w^q\), proving \eqref{e:ALT}.

\subsection{A probability measure with an exact change of variable}

Let \(d=1/a\). On \((0,d)\) take
\[
 \dd\mu(b)=\frac{\sin\pi a}{\pi}
                 \left(\frac{d-b}{b}\right)^a\dd b .
\]
The beta integral shows that the total mass is \(ad=1\).
Let \(B\) be multiplication by \(b\) on \(L^2(\mu)\) and
\(u=1\). Then
\[
 1+\ell(t)=(1+d/t)^a .
\]
For example, after setting \(b=dy/(1+y)\), the integral for
\(\ell(t)\) reduces to \(\sin(\pi a)/\pi\) times the integral
of \(y^{-a}\big((y+t/(t+d))^{-1}-(y+1)^{-1}\big)\).
The Gram formula \eqref{e:K} applies, since the diagonal
\(\ee^{-\theta x}L'(x)\) is integrable. Here
\[
 L(x)=a\,z(x),\qquad z(x)=\log(1+\ee^x/a),\qquad
 \frac{\sinh((z(x)-z(y))/2)}{\sinh((x-y)/2)}
                =\sqrt{z'(x)z'(y)}.
\]
The unitary change of variable \(x\mapsto z\in(0,\infty)\)
therefore gives the kernel \(w(z)^{1/2}k_a(z-z')w(z')^{1/2}\)
with \(w(z)=[a(\ee^z-1)]^{-\theta}\).
Compress first to compact intervals in \((0,\infty)\).
By eigenvalue monotonicity and \eqref{e:ALT},
\[
 \tr K^q\ge \J\int_0^\infty [a(\ee^z-1)]^{-p}\dd z
             =\J a^{-p}\frac{\pi}{\sin\pi p}.
\]
This lower bound is available to the finite-dimensional
supremum. Approximate \(B\) in norm by multiplication by
nonnegative step functions. Each step operator and its
perturbation agree on the orthogonal complement of the
finite-dimensional space of step functions for the partition.
Their powers converge in norm, so every fixed finite sum for
the limit passes to the supremum. Increasing the length of
the sum proves \eqref{e:full}. The upper bound in
Proposition~\ref{p:strong} at \(k=\infty\) and
Lemma~\ref{l:reduce} now prove Theorem~\ref{t:full}.

\subsection{An interlacing of finite order}

We next compress a nearly constant slope to a prescribed
number of spectral intervals. The rate in this construction
will match the exponent in \eqref{e:tailas}.

\begin{lem}\label{l:grid}
Fix \(0<A_0<2\pi^2 q\) and let \(D_0=21\).
For any positive integer \(N\) and all sufficiently small \(p\)
there is a real pair with positive rank-one difference of
trace at most one, of order at most
\begin{equation}\label{e:count}
 \frac{N(N+1)/2+D_0N}{p A_0},
\end{equation}
whose Gram kernel satisfies
\begin{equation}\label{e:finite}
 p\tr K^q\ge \J-C_{q,A_0}(p+N\ee^{-N}).
\end{equation}
\end{lem}

\begin{proof}
Let \(I_j=[j/p,(j+1)/p]\), \(0\le j<N\),
and \(I=[0,N/p]\). In \(I_j\) put
\[
 h_j=\frac{A_0}{N-j+D_0},\qquad n_j=\lfloor 1/(ph_j)\rfloor .
\]
All \(h_j<1\). Starting at \(j/p\), divide the first
\(n_j h_j\) units into periods of length \(h_j\).
Fill the initial \(a\)-fraction of each period and leave
the final incomplete portion of \(I_j\) empty.
Take \(\eta\) to be the indicator of the filled intervals
on \(\R\), zero outside \(I\). A filled interval
\([r,r+ah_j]\) gives eigenvalues \(\ee^{-r},\ee^{-r-ah_j}\).
They form one strict interlacing. The converse construction
following \eqref{e:L} gives a single rank-one difference,
and its trace is at most one since all intervals in the
original variable lie in \([0,1]\). The order is
\(\sum n_j\), bounded by \eqref{e:count}.

\subsection*{Accuracy in a narrow strip}
Choose \(0<d<1/2\) so that \(2\pi(\pi-d)>A_0/q\).
For \(|\im x|\le d,\ \re x\in I_j\), write
\(d_j(t)=\dist(t,\partial I_j)\). Then
\begin{equation}\label{e:smooth}
 |L'(x)-a|\le C_{q,A_0}
       \big(\ee^{-A_0/(q h_j)}+\ee^{-d_j(\re x)}\big).
\end{equation}
Indeed the convolution \(h_0*\eta\) extends to this strip.
Compare \(\eta\) to the infinite periodic extension of the
pattern on \(I_j\). The discrepancy is outside \(I_j\) or
within one unit of its right end. Exponential decay of \(h_0\)
on the strip gives the second term.
The periodic indicator has constant coefficient \(a\) and
all coefficients bounded by one. After convolution, use
\eqref{e:transform} at the remaining frequencies \(2\pi l/h_j\).
The sum of their absolute values on the strip is bounded by
\[
 C\sum_{l\ge1}(1+l/h_j)\exp(-2\pi(\pi-d)l/h_j)
 \le C_{q,A_0}\ee^{-A_0/(q h_j)}.
\]
The strict choice of \(d\) absorbs the prefactor.

For any real \(y<x\), the occupied length in \([y,x]\)
is at most \(a(x-y)+2\), since only the two cut periods
can contribute excess. Averaging against \(h_0\) gives
\(0\le L(x)-L(y)\le a(x-y)+2\). Also \(L'\) is bounded
throughout the strip by the \(L^1\) bound on the translated
\(h_0\). Thus, with \(y\) real, \(x\) in the strip,
\(r=|\re x-y|\), both
\[
 B(x,y)=\frac{\sinh((L(x)-L(y))/2)}{\sinh((x-y)/2)}
       \quad\text{and}\quad k_a(x-y)
\]
are bounded by \(C\exp(-c r)\), for some \(c>0\) depending
on \(q\). Near the diagonal the singularity is removable.
If \(\re x,y\in I_j\), then
\begin{equation}\label{e:kernelcompare}
 |B(x,y)-k_a(x-y)|\le
 C\ee^{-cr}\big(\ee^{-A_0/(q h_j)}
       +\ee^{-d_j(\re x)}+\ee^{-d_j(y)}\big).
\end{equation}
Indeed integrate \eqref{e:smooth} on the segment from \(y\)
to \(x\). On this segment distance to the boundary is at
least the smaller endpoint distance. For the difference of
the two numerators use the integral of the derivative of
\(\sinh\) between their two arguments. Its growth is at most
\(C\exp(ar/2)\), whereas the denominator has size comparable
to \(\exp(r/2)\) for \(r\ge1\). Decreasing \(c\) absorbs
\(1+r\). For \(r\le1\) the factor \(|x-y|\) from integration
cancels the denominator near zero.

\subsection*{Summing the singular-value powers}
Let \(K_I\) denote the compression to \(I\), and let \(K_{a,I}\)
have kernel \(\ee^{-\theta(x+y)/2}k_a(x-y)\) there. We claim
\begin{equation}\label{e:idealerror}
 \tr|K_I-K_{a,I}|^q
 \le C_{q,A_0}\sum_{j=0}^{N-1}\ee^{-j}
                      \big(1+p^{-1}\ee^{-A_0/h_j}\big).
\end{equation}
Subdivide each \(I_j\) into cells of equal length in
\([d/8,d/4]\), which is possible for small \(p\).
On a pair of cells with centers \(u,v\), expand the kernel
difference in the first variable about \(u\). Use the disk
of radius \(d/2\). If the bound on that disk for real \(y\)
in the second cell is \(M\), the term of degree \(l\)
has rank at most one and norm at most \(C M 4^{-l}\),
by Cauchy's estimate and the two cell lengths. Thus the
\(q\)-th power sum of this block is at most \(C_q M^q\).
In particular entrywise bounds here are used only after
analytic expansion.

For cells in the same \(I_j\), \eqref{e:kernelcompare}
and the exponential weights permit
\[
 M^q\le C \ee^{-j}\ee^{-c'|u-v|}
  \big(\ee^{-A_0/h_j}+\ee^{-q d_j(u)}+\ee^{-q d_j(v)}\big).
\]
If the disk leaves \(I_j\) in real part, the second term
in parentheses is bounded below and the crude strip bound
suffices. Summing the first term costs \(O(1/p)\) cells
with bounded exponential row sums. Each endpoint term sums
to \(O(1)\) after removal of \(\ee^{-j}\).
For cells in different intervals, let \(j\) be the earlier
interval index. The bound \(C\ee^{-j}\ee^{-c'|u-v|}\)
sums to \(O(\ee^{-j})\) across its right endpoint, by two
geometric series. The sums over both orientations have
the same estimate. Subadditivity gives \eqref{e:idealerror}.

The right side of \eqref{e:idealerror} is bounded by
\(C(1+p^{-1}N\ee^{-N})\), since \(j+A_0/h_j=N+D_0\).
By \eqref{e:ALT} with \(w(x)=\id_I(x)\ee^{-\theta x}\),
\[
 p\tr K_{a,I}^q\ge \J(1-\ee^{-N}).
\]
Now use subadditivity and \(\tr K^q\ge\tr K_I^q\)
to obtain \eqref{e:finite}.
\end{proof}

\section{The short end and the dimension threshold}\label{s:short}

\subsection{An almost uniform splitting of a rank-one change}
We first prove \eqref{e:short}. The construction works uniformly
for \(q\) bounded away from zero up to \(q=1\) when \(pk\to0\).
The upper bound is in Lemma~\ref{l:reduce}. For the lower bound
take \(d\to\infty\) with \(dk\theta\to0\) and define
\begin{equation}\label{e:shortgrid}
 \alpha_i=(1-(i-1)/k)^{1/\theta}\quad(1\le i\le k),
 \qquad \beta_i=\ee^d\alpha_{i+1}\quad(i<k),\qquad \beta_k=0.
\end{equation}
The spectra interlace strictly for small \(p\), with
\(\beta_i/\alpha_i,\alpha_{i+1}/\beta_i\le\rho\to0\)
where defined, since \(\alpha_{i+1}/\alpha_i\le\ee^{-1/(k\theta)}\).

For clarity we give the overlapping eigenbases explicitly.
Use positive square roots in
\[
 u_i^2=\frac{\prod_j(\alpha_i-\beta_j)}
             {\prod_{l\ne i}(\alpha_i-\alpha_l)},\qquad
 v_j^2=-\frac{\prod_i(\beta_j-\alpha_i)}
             {\prod_{l\ne j}(\beta_j-\beta_l)},\qquad
 X_{ij}=\frac{u_i v_j}{\alpha_i-\beta_j}.
\]
The matrix \(X\) is orthogonal and
\(\diag(\alpha)-X\diag(\beta)X^*=\uone\).
Indeed \(1-\sum_j v_j^2/(t-\beta_j)\) equals
\(\prod(t-\alpha_j)/\prod(t-\beta_j)\) by partial fractions.
Its values and derivatives at the \(\alpha_i\)'s give
\(XX^*=I\) and \(Xv=u\), and
\(\diag(\alpha)X-X\diag(\beta)=uv^*\).
The trace of the perturbation is at most one.

All constants in the following estimates are independent
of \(k\) for \(\rho\le1/2\). Factoring out the larger term
in each difference gives
\[
 u_i^2\le C\alpha_i\prod_{l<i}\frac{\beta_l}{\alpha_l},
 \qquad
 v_j^2\le C\alpha_j\prod_{l<j}\frac{\alpha_l}{\beta_l}.
\]
The remaining numerator factors are at most one, and the
denominator factors have product at least
\(\prod_{l\ge1}(1-\rho^{2l})^2\).
For \(i<j\), it follows that
\(|X_{ij}|^2\le C\prod_{i\le l<j}\alpha_{l+1}/\beta_l
 \le C\rho^{j-i}\).
For \(i>j\) use
\[
 |X_{ij}|^2\le C\frac{\alpha_i}{\beta_j}
                   \prod_{j<l<i}\frac{\beta_l}{\alpha_l}
 \le C\rho^{i-j}.
\]
Thus \(X_{ii}=1+o(1)\) uniformly by orthogonality and positivity
of the diagonal. The powered difference between the two bases has
entries \((\alpha_i^\theta-\beta_j^\theta)X_{ij}\).
Its diagonal equals \((1+o(1))/k\) uniformly by \eqref{e:shortgrid}.
The off-diagonal entries have absolute values at most
\(C k^{-1}(1+|i-j|)\rho^{|i-j|/2}\). The row and column sums
of these absolute values are \(o(1/k)\). Hence all \(k\)
singular values are \((1+o(1))/k\). This proves
\eqref{e:short}, including bounded \(k\).

\begin{proof}[Proof of Theorem~\ref{t:dim}]
It suffices for the lower estimate on \(V_{p,q,k}\) to consider
the full sum in order \(k\). Given \(\kappa<2\pi\sqrt q\),
take \(\kappa^2/2<A_0<2\pi^2 q\). For large \(b=pk\) we may
use \(N=\lfloor\sqrt{2A_0 b}-D_0-1\rfloor\)
in Lemma~\ref{l:grid}, by \eqref{e:count}. The denominator
is at most one. Then \(N\ee^{-N}\le C_{q,\kappa}\ee^{-\kappa\sqrt b}\).
For bounded \(b\) increase the constant and use positivity.

For the upper estimate we prove the more precise inequality
\begin{equation}\label{e:alltail}
 V_{p,q,k}\le \J+C_qp-s\TT_q(b).
\end{equation}
For \(\Rk\) this is Proposition~\ref{p:strong}.
If \(k\ge m=\lfloor p^{-1/2}\rfloor\), then
\(\Rk\ge N_{p,q,m}\ge c_q p^{-(1-q)/2}\)
by \eqref{e:short}. Thus \eqref{e:transfer} increases
the normalized bound by \(o_q(p)\).
If \(k<m\), then \(p\cl^{-q}\Dk\le C_q(pk)^{1-q}=o_q(1)\),
whereas \(\J-s\TT_q(b)\ge q\J>0\).
This proves \eqref{e:alltail} and hence \eqref{e:cost}
by \eqref{e:tailas} and positivity of the tail on bounded sets.

Finally let \(L=\log(1/\eps)\). For any fixed \(0<d<1\),
if \(2\pi\sqrt{qb}\le(1-d)L\), the lower bound for
the cost exceeds \(\eps\J+O_q(p)\) as \(\eps\to0,\ p=o(\eps)\).
At the first integer \(k\) with \(2\pi\sqrt{qb}\ge(1+d)L\)
choose \(\kappa\) close enough to \(2\pi\sqrt q\) to make
the upper bound \(o(\eps)\). Let \(d\downarrow0\).
Theorem~\ref{t:full} allows either target in \eqref{e:dim}.
\end{proof}

\subsection{The joint limit at the trace index}
We finish Theorem~\ref{t:short}. In this subsection \(q\uparrow1\)
and \(p\downarrow0\) with no rate restrictions. For a positive
rank-one perturbation of trace one put \(Y=A^\theta-B^\theta\).
Theorem~\ref{t:full} at output exponent \(1/2\) and input
exponent \(\theta/2\) gives \(\tr Y^{1/2}\le C\theta^{-1/2}\).
Also \(\tr Y\le1\). For \(q>1/2\) interpolate these two scalar
power sums at \(q\). By the full-sum reduction,
\begin{equation}\label{e:total}
 \DD\le (C^2/\theta)^{1-q}=(1+o(1))p^{q-1}.
\end{equation}

To transfer this estimate uniformly to partial sums even when
\(\DD\) stays bounded, normalize \(x_j=s_j(A-B)^p\) as
in Lemma~\ref{l:reduce}. Set \(m=\lfloor sk\rfloor\),
\(Q=\sum_{j\le m}x_j\).
The first \(m\) increments cost at most \(\DD Q\).
The remaining difference has leading \(k\) input powers
\(x_{m+1},\ldots,x_{m+k}\). By \eqref{e:ando} and concavity
its cost is at most
\[
 k^s\left(\sum_{j=m+1}^{m+k}x_j^{1/q}\right)^q
 \le (kx_{m+1})^s
        \left(\sum_{j=m+1}^{m+k}x_j\right)^q
 \le s^{-s}(1-Q+s)^q .
\]
Indeed \(kx_{m+1}\le k/(m+1)\le1/s\) and
\(\sum_{j=k+1}^{k+m}x_j\le m/k\).
The last bound is \(1-Q+o(1)\) uniformly for \(Q\in[0,1]\).
Hence \(\Dk\le\DD+o(1)\), since \(\DD\ge1\).
Together with \eqref{e:total} and \(\Dk\le k^{1-q}\)
this proves the upper bound in \eqref{e:joint}.

For the lower bound, take
\[
 m=\min\!\left(k,\left\lfloor\frac{\max(\sqrt p,s)}p
                                      \right\rfloor\right).
\]
Then \(pm\to0\), so \eqref{e:shortgrid} gives
\(\Nk\ge(1-o(1))m^{1-q}\).
The ratio of \(m\) to \(\min(k,1/p)\) is between
\(s/2\) and one for small \(p\).
Raising the ratio to \(s\) gives the assertion, also for
\(k=\infty\).

\section{Which spectra attain the leading term?}\label{s:rigid}

\begin{proof}[Proof of Theorem~\ref{t:rigid}]
If the pairs are extremizing, Proposition~\ref{p:strong} and
Theorem~\ref{t:full} give
\[
 p\int_0^\infty\ee^{-px}|h_\tau*(\eta-a)(x)|^2\dd x\to0 ,
\]
since \(W(x)\ge\ee^{-px}/2\) there. We show that this condition
with either \(h_\tau\) or \(h_0\) is equivalent to assertion 3.

Write \(\|g\|_{(p)}^2=p\int_0^\infty\ee^{-px}|g(x)|^2\dd x\).
For uniformly bounded functions \(g_p\) with \(\|g_p\|_{(p)}\to0\),
every fixed translate also has norm tending to zero, by changing
variables. Thus \(\|f*g_p\|_{(p)}\to0\) for \(f\in L^1\),
by the integral triangle inequality and dominated convergence.
If \(\widehat f\) is smooth and compactly supported,
\(\widehat f/\widehat h\) has the same properties for
\(h=h_\tau\) or \(h_0\), by \eqref{e:transform}.
Hence \(f=g*h\) with \(g\) a Schwartz function.
This gives assertion 3 for such \(f\) from either condition.
These \(f\)'s are dense in \(L^1\), by first approximating by
Schwartz functions and then cutting off their Fourier transforms
smoothly. Since \(|\eta-a|\le1\), the equivalence follows.

\subsection*{A large compression with a uniform slope bound}
Assume assertion 2. Fix \(T>0\), let \(I=[0,T/p]\), and
extend \(\id_I|L'-a|\) by zero outside \(I\). Its integral is
\(o(1/p)\) by Cauchy--Schwarz. There is a set \(G\subset I\)
with \(|I\setminus G|=o(1/p)\) such that
\begin{equation}\label{e:uniformslope}
 \sup_{x,y\in G}|v(x,y)-a|=o(1).
\end{equation}
Indeed discard points where some interval containing the point
has average of the extended function above
\(d_p=(p\int_I |L'-a|)^{1/2}+p\). The discarded length is
at most \(3\int_I |L'-a|/d_p\). For this weak maximal bound,
cover any compact subset of the discarded set by finitely
many such intervals, slightly enlarged if necessary. Choose
successive longest intervals disjoint from those already
chosen. Their triples cover the subset. This proves the
bound and \eqref{e:uniformslope}, using continuity for
the diagonal.

Let \(K_G\) be the compression to \(G\). On \(G\times G\)
the kernel differs from
\[
 \ee^{-\theta(x+y)/2}k_a(x-y)
\]
by at most \(o(1)(1+|x-y|)\ee^{-c|x-y|}\).
This follows by differentiating \(k_v\) on a fixed compact
neighborhood of \(a\) in \((0,1)\). Both compressed operators
have uniformly bounded norms by the integral row bound.

\subsection*{Moments}
For each positive integer \(l\),
\begin{equation}\label{e:mom}
 p\tr K_G^l\ \longrightarrow\
 \int_0^T\!\int_\R\ee^{-lt/q}\sig(z)^l\fm\dd t .
\end{equation}
For \(l=1\) use the diagonal Gram formula.
For \(l\ge2\) use the cyclic kernel integral for the trace,
which follows by composing Hilbert--Schmidt kernels.
Replacing each factor by the constant-slope kernel costs
\(o(1)\) after multiplication by \(p\). Indeed one integration
has length \(T/p\), and the other \(l-1\) differences
have integrable exponential bounds. Restoring \(I\setminus G\)
in that integral costs \(O_l(p|I\setminus G|)\) for fixed \(q\).
For the integral on \(I^l\) hold the \(l-1\) successive
differences fixed and use \(t=p x_1\) for the remaining
variable. At each \(0<t<T\), the domain in the differences
approaches \(\R^{l-1}\) and the weight approaches
\(\exp(-lt/q)\). Dominated convergence and the convolution
formula \(k_a^{*l}(0)=\int\sig^l\dd z/(2\pi)\)
give \eqref{e:mom}.

Equivalently the finite measures placing mass \(p\lambda\)
at each eigenvalue \(\lambda\) of \(K_G\) converge weakly
on a common compact interval to the measure formed from
\(y=\exp(-t/q)\sig(z)\) with weight \(y\dd t\,\dd z/(2\pi)\)
for \(0<t<T\). This follows by polynomial approximation.
The limit has no atom at zero. Thus we may test it against
\(F(y)/y\) for Lipschitz \(F\) vanishing at zero, by cutting
off near zero and using the boundedness of the quotient.

The eigenvalues of the compression are dominated term by term
by those of the full positive operator. Their \(\ell^1\)
distance equals the trace difference, and
\[
 p(\tr K-\tr K_G)\le
       \frac{p}{1-\theta}+p|I\setminus G|+q\ee^{-T/q}
\]
by \(L'\le\min(1,\ee^x)\).
This bound times the Lipschitz constant controls the error
for \(F\). Letting \(T\to\infty\) proves \eqref{e:law}
for these tests.

Finally \(F_\epsilon(y)=y(y+\epsilon)^{q-1}\) is Lipschitz
on \([0,\infty)\) and increases to \(y^q\) as \(\epsilon\downarrow0\).
The resulting lower limit of \(p\tr K^q\) is at least
\(\int_0^\infty\int\ee^{-t}\sig(z)^q\fm\dd t=\J\).
Theorem~\ref{t:full} supplies the upper bound. This proves
assertion 1 and the remaining test in \eqref{e:law}.
\end{proof}

\begin{cor}\label{c:profile}
Along every extremizing sequence in Theorem~\ref{t:rigid},
if \(pk\to b\in(0,\infty)\), then
\begin{equation}\label{e:profile}
 p\Psum{q,k}Z\longrightarrow \J-\TT_q(b).
\end{equation}
\end{cor}

\begin{proof}
For the upper bound use
\[
 p\Psum{q,k}Z\le pk\lambda_b+p\tr(Z^q-\lambda_b I)_+ .
\]
The function \(y\mapsto(y^q-\lambda_b)_+\) is Lipschitz
on \([0,\infty)\) and vanishes at zero.
By \eqref{e:law} the right side tends to the integral of
\(Y\) over \(Y>\lambda_b\), which equals \(\J-\TT_q(b)\).
For the reverse inequality fix \(\lambda>\lambda_b\).
The number of eigenvalues of \(Z^q\) above \(\lambda\),
multiplied by \(p\), tends to the measure of \(Y>\lambda\).
Indeed approximate the indicator from both sides by Lipschitz
functions of \(y\) vanishing near zero. The level set
\(Y=\lambda\) has measure zero. This limit is strictly less
than \(b\), so all these eigenvalues can be kept. Their scaled
sum converges to the integral of \(Y\) there by using the
same count and the positive part at \(\lambda\).
Let \(\lambda\downarrow\lambda_b\).
\end{proof}

\begin{ex}[Equally spaced logarithms]\label{ex:period}
In the example after Theorem~\ref{t:rigid}, the trace before
rescaling is
\[
 \frac{(1-\ee^{-vh})(1-\ee^{-nh})}{1-\ee^{-h}}\to v.
\]
The rescaling thus translates the pattern by a bounded amount.
Away from its two ends, \(h_0*\eta\) differs from \(v\) by
\(O(h)\) and an exponentially decaying boundary term.
For the periodic extension, subtract the mean on each period,
using a primitive bounded by \(h\) and integrability of \(h_0'\).
The two omitted tails of the convolution give the boundary term.
Since \(pnh\to\infty\), the weighted mean square relative to
\(v\) tends to zero. Thus the test relative to \(a\) tends
to \((v-a)^2\).

For example, take \(q=1/2,\ p=0.0048,\ n=2300,\ h=0.69\).
Using the numerical maximizing density in Table~\ref{tab:one},
the scaled power sum \(p\tr Z^q\) is about \(0.36496\).
At \(v=0.4\) it is about \(0.30730\).
The first value exceeds the limiting maximum \(0.362911\)
by about \(0.00205\). The upper bound in \eqref{e:deficit}
includes a remainder of order \(p\).
\end{ex}

\section{Spectra on a tower of Gaussian norms}\label{s:tower}
Fix $0<q<1$ and let $0<p<q$. The Gaussian norm $N(z)=|z|^2$
gives a nested family of multiplicative grids by repeated
extraction of positive square roots. Write $\rho_0=N(1+i)=2$,
$\rho_{j+1}=\sqrt{\rho_j}>0$ and $G_r=\{\rho_r^m:m\in\mathbb Z\}$.
We restrict both spectra to a single translate $cG_r$ under multiplication,
with the same $c>0$ for the two matrices. The ratio is invariant under common
scaling, so one can take $c=1$ before normalizing the trace.

Denote by $D^{\rm grid}_{p,q}(n,r)$ the supremum of $\mathcal R_{p,q}(A,B)$ over positive
definite pairs of order at most $n$ with $A-B\ge0$ of rank one and
$\operatorname{spec}(A)\cup\operatorname{spec}(B)\subset cG_r$.

\begin{cor}\label{c:grid} For arbitrary integer budgets $n=n(p)\ge1$ and $r=r(p)\ge0$,
as $p\downarrow0$,
\[
 \boxed{\quad D^{\rm grid}_{p,q}(n,r)/D_{p,q}\longrightarrow1
 \quad\Longleftrightarrow\quad pn\longrightarrow\infty
 \quad\text{and}\quad r\longrightarrow\infty .\quad}
\]
In particular, once $pn\to\infty$, the depth may increase arbitrarily slowly.
This statement concerns relative convergence without a prescribed rate.

\end{cor}
\begin{proof}
\emph{Necessity.} Choose admissible pairs whose
ratios divided by $D_{p,q}$ tend to one. The dimension part of Theorem~\ref{t:dim} gives
$pn\to\infty$. Normalize $\tr(A-B)=1$. In decreasing order the eigenvalues
$\alpha_j,\beta_j$ of $A,B$ interlace. Put
\[
 \eta(x)=\sum_j {\bf1}_{(\beta_j,\alpha_j)}(e^{-x}),\qquad
 d\mu_p(x)=p e^{-px}{\bf1}_{[0,\infty)}(x)\,dx.
\]
If $r\le r_0$ along a subsequence, then $\eta$ is constant with value 0 or 1 almost
everywhere on each cell of a translated lattice of fixed mesh
$d=2^{-r_0}\log 2$. This uses $G_r\subset G_{r_0}$. Take a nonnegative kernel
$f$ of integral one supported on $[-d/4,d/4]$. On the middle half of every
cell, $f*\eta$ equals the cell value almost everywhere. These middle halves
have joint $\mu_p$-mass tending to $1/2$, uniformly in the translation.
Indeed the weight varies by a factor at most $e^{pd}$ on a cell and the first
incomplete cell has mass at most $pd$. Thus for the optimizing density
$a=a_q\in(1/2,1)$ the squared $L^2(\mu_p)$ distance from $f*\eta$ to $a$
has lower limit at least $\min(a,1-a)^2/2$. This contradicts Theorem~\ref{t:rigid}.

\emph{Sufficiency.}
Write $a=a_q$. Assume $pn\to\infty$ and $r\to\infty$. For sufficiently small $p$ set
\[
 M=2^{\lfloor\frac12\log_2(\min\{pn,2^r\})\rfloor},\qquad
 h=\frac{\log 2}{M},\qquad v=\frac{\lfloor aM+1/2\rfloor}{M}.
\]
Then $M\to\infty$, $0<v<1$, $|v-a|\le 1/(2M)$ and $M^2$ divides $2^r$.
For $0\le j<n$ take the two lists
\[
 \alpha_j=2^{-j/M},\qquad \beta_j=2^{-(j+v)/M}.
\]
Both lists lie in $G_r$ and interlace strictly. To realize them, let
$B=\operatorname{diag}(\beta_j)$, $A=B+uu^{\mathsf T}$, where
\[
 u_i^2=-\frac{\prod_{j=0}^{n-1}(\beta_i-\alpha_j)}
                  {\prod_{j\ne i}(\beta_i-\beta_j)}>0.
\]
Interlacing gives the sign. The determinant lemma gives
$\det(zI-A)/\det(zI-B)=1-\sum_i u_i^2/(z-\beta_i)$.
This function has the same residues and value at infinity as
$\prod_j(z-\alpha_j)/(z-\beta_j)$, hence the prescribed eigenvalues.

Here $pnh\ge(\log 2)\sqrt{pn}\to\infty$ and
\[
 T=\tr(A-B)=\frac{(1-e^{-vh})(1-e^{-nh})}{1-e^{-h}}\longrightarrow a.
\]
After division by $T$, the shift in logarithmic coordinates agrees on
$[b,L]=[\log T,\log T+nh]$ with a periodic indicator $g$ of period $h$
and mean $v$, and vanishes off that interval. Eventually $b<0<L$.
The function $g-v$ has a periodic primitive of supremum norm at most $h$.
For $h_0(x)=1/(2(\cosh x+1))$, integration by parts gives
$\|h_0*(g-v)\|_\infty\le h\|h_0'\|_1$. Since $h_0(x)\le e^{-|x|}$,
for $0\le x\le L$ the two omitted tails contribute at most $e^{b-x}+e^{x-L}$.
Their squared integrals against $\mu_p$ are bounded separately by
$p e^{2b}/(2+p)$ and $p e^{-pL}/(2-p)$. The remaining half-line
has mass $e^{-pL}$. As $\int h_0=1$, this proves
\[
 \int |h_0*\eta-a|^2\,d\mu_p
       =O_q(M^{-2}+p+e^{-pnh})=o(1).
\]
Theorem~\ref{t:rigid} now gives the asserted relative limit. The displayed error controls
the smoothed spectral shift. No rate for the power-sum ratio is needed.
\end{proof}

\begin{ex}[Four levels of the tower]
At $q=1/2$ the target density is about $0.726166$. With $M=4$ the nearest
choice is $v=3/4$. Each group of four lattice steps at depth four has
endpoints $\rho_4^{-4j}$ and $\rho_4^{-(4j+3)}$. The spectral shift occupies
three of the four steps. The depth must increase to approach the sharp
leading term in the limit.
\end{ex}

\section{Operators and further questions}

The estimates for arbitrary order also apply to bounded positive
operators on Hilbert space, with approximation numbers in the
partial sums. Compress the two operators by the same finite-rank
projections tending strongly to the identity. Their powers,
extended by zero on the complement, converge strongly,
by polynomial approximation on a common compact interval.
Each finite set of leading approximation numbers of the
difference of the powers is captured from below to arbitrary
accuracy by a finite collection of test spaces by the min--max
principle. Convergence is uniform on these spaces, while
the input difference compresses exactly. Taking the limit
gives the finite-sum estimates. Increasing the length gives
the full estimate when the input is in \(S_p\).
For nonseparable spaces use the net of finite-dimensional
subspaces. Positive rank-one differences stay positive of
rank at most one under compression. Finite matrices already
give the suprema.

For fixed \(0<q<1\), the optimal partial-sum constant when
\(pk\) approaches a positive finite number remains to be found.
Formula~\eqref{e:profile} assumes extremality for the
full sum. A pair chosen to optimize only a prescribed fraction
of the spectrum can have a different spectral shift.
The two-sided estimate \eqref{e:cost} fixes the exponential
rate of the loss at large \(pk\). Its exact prefactor and
the next term in \eqref{e:asymp} are open here.

The nineteen checks in \texttt{anc/} include the two-dimensional
example, the Gram formula, the translated window identities,
spectral allocation, finite interlacings, and the construction
in Section~\ref{s:tower}. They also evaluate \eqref{e:S}.
The proofs are independent of the numerical calculations.

\section*{Contributions and AI assistance}
Rui Hao directed the research on small powers of positive matrices and selected the problems studied here.

ChatGPT and Codex assisted with the mathematical arguments, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}